\documentclass{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\DD}{\widehat D}
\newcommand{\LL}{\widehat L}

\title[Prescribing a crossing in a triangulated disk]{Prescribing a
crossing in a triangulated disk and routing paths through
tetrahedralizations}
\author{Nazeeh Abdul-Hadi}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
Mark pairs of boundary sides of a triangulated disk and join them
by disjoint paths of triangles. We prove that any specified interior
side can be crossed when the matching is nonempty and noncrossing,
the disk has no chord, and each proper path between boundary vertices
has length strictly greater than the number of pairs it separates.
The crossing can be the last edge of a simple path of crossed
sides from the boundary. We deduce a decomposition classifying
every interior side as forced, optional or unused.
A geometric application gives a sufficient condition for disjoint
paths covering a tetrahedralization on the given vertices, allowing
polygonal facets. In a rational example with six contacts every
interior side is individually optional, yet the prescribed paths
cannot cover any filling of the region. Releasing one contact
suffices for a Hamiltonian cycle of the full polytope.
\end{abstract}
\maketitle

\section{Introduction}

When disjoint paths join given terminals, which edges can occur
on at least one of the paths? We consider the weak dual of a
triangulated disk, with the terminals on the rim. Our motivation is
an assembly problem in three dimensions. A Hamiltonian path can
enter and leave a region many times. To replace the region without
changing the exterior order one must preserve pairs of contacts.
In a cone on a disk a single passage across a chosen side can
supply the first tetrahedron for a sequence of geometric flips.

Let $D$ be a finite simplicial triangulation of a closed disk.
Call its boundary the \emph{rim} and its vertices \emph{sites}.
The word \emph{side} means an edge of $D$. Mark some rim sides,
each once, and pair the marks by a noncrossing matching $M$.
Thus no two pairs alternate around the rim. Draw the marks at
the midpoints of their sides. A \emph{linkage} consists of a
simple path of triangles for each pair, consecutive triangles
sharing a side, and the first and last containing the corresponding
marks. No triangle occurs twice in the system. A path can be a
single triangle. The linkage crosses the sides shared at successive
steps. Its boundary contacts are the marks. Triangles may be missed.

For rim sites $u,v$ let $\rho(u,v)$ be the number of pairs having
one mark on each of the two rim arcs from $u$ to $v$. A \emph{proper}
path in the graph of $D$ has distinct rim ends, all interior sites
off the rim, and no rim side. A \emph{chord} is an interior side with
both ends on the rim. We call the request \emph{strict} if $D$ has
no chord and every proper path from $u$ to $v$ has length greater
than $\rho(u,v)$. In particular there is no condition of strict
inequality on a rim side.

\begin{theorem}\label{thm:main}
Suppose the request is strict and $M$ is nonempty. Given any
interior side $e$, there is a linkage crossing $e$. It can be
chosen so that the crossed sides include a simple path of sites
starting on the rim, otherwise off the rim, and ending with $e$.
\end{theorem}

There are no bounds on the number of pairs or on their nesting.
The path of sites is in the primal graph. Its successive sides
can be crossed by different members of the linkage. The pair
that uses $e$ is free. Section~\ref{sec:alg} also gives a test
when the pair is specified.

\begin{theorem}\label{thm:class}
Given a feasible request, one can cut the disk in polynomial
time into pieces with independent induced requests. The sides
of each cut are all forced or all unused. Each final piece is
empty of marks or has a nonempty strict request. Every interior
side of a piece of the latter kind is optional, and one can
simultaneously prescribe one interior crossing or one triangle
to visit in each such piece.
\end{theorem}

Here \emph{forced} means crossed by every linkage, \emph{unused}
means crossed by none, and \emph{optional} means both choices
occur. The last assertion concerns one choice per piece.
For example, triangulate a quadrilateral by joining an interior
point to its four corners and mark opposite rim sides. The two
possible paths use different arcs of a four-cycle. Every interior
side is optional, and no path with the given ends visits all four
triangles.

\subsection*{Relation to previous work}
Robertson and Seymour~\cite{rs} treated disjoint paths with given
ends on a disk and on a cylinder. For the disk, the noncrossing
and cut conditions give feasibility. See also Ding, Schrijver
and Seymour~\cite[p.~115]{dss} and Schrijver~\cite[Theorem~3]{hr}.
We use the corresponding elementary tree metric formulation.
The decision problem with one specified pair required to cross
$e$ can also be reduced to the cylinder problem by breaking
the dual edge at a small hole and trying the two assignments of
the resulting ends. Schrijver~\cite{hom} treats disjoint paths
in prescribed homotopy classes. Our question in
Theorem~\ref{thm:main} is a structural one. Why does strictness
in the original disk guarantee an admissible choice of a pair
at \emph{every} side? We prove this by bounding intervals on
the boundary of a cyclic cover.

The geometric question, Problem~29 of the Open Problems
Project~\cite{topp}, asks whether every convex three-polytope has
a tetrahedralization using only its vertices whose face-adjacency
dual has a Hamiltonian path. The rendering problem was studied
by Arkin, Held, Mitchell and Skiena~\cite{arkin}. Chin, Ding
and Wang~\cite{chin} and Escalona, Fabila-Monroy and
Urrutia~\cite{esc} give limitations of pulling constructions.
The latter authors also study the use of Steiner points.

The simple-polytope and two-plane constructions and a marked
triangular section appear in~\cite{notes}. The section illustrates
the loss of information in recording only the existence of a path
on each side. Related results give prescribed paths in a single
edge star~\cite{stars}, repairs of a missed cell at three
degree-five sites~\cite{punctures} and a construction with
parallel paths~\cite{parallel}. Here we use the classification of
crossings for arbitrary noncrossing requests to find a spanning
system under the convexity hypotheses of
Theorem~\ref{thm:tiles}. We then give a six-contact obstruction
with no coplanar quadruple. The general existence question
remains open.

\section{The boundary tree}\label{sec:tree}

Represent the pairs by disjoint simple arcs in the disk with
interiors off the rim. Make a tree $K$ whose vertices are the
resulting regions and whose edges are the arcs. Indeed each
successive arc splits one region in two. Label a rim site $v$
by its region $L(v)$. One can also take for this label the
set of arcs separating $v$ from a fixed rim site. Two labels
are then at distance the size of their symmetric difference.
In particular
\[
                    d_K(L(u),L(v))=\rho(u,v).
\]
The labels, and the tree up to isomorphism preserving the edge
names, depend only on $M$. A walk around the rim traces the
contour of $K$, traversing each tree edge once in each direction
and pausing at unmarked sides.

We record the feasibility criterion, allowing some sides of $D$
to be closed to crossings. A closed marked rim side precludes a
linkage. Give all closed sides length zero and all others
length one. Write $d_D$ for the resulting shortest path
pseudometric.

\begin{lemma}\label{lem:metric}
A linkage avoiding the closed sides exists exactly when
\begin{equation}\label{eq:metric}
             d_D(u,v)\ge \rho(u,v)
             \qquad\text{for every two rim sites }u,v .
\end{equation}
\end{lemma}
\begin{proof}
Draw a linkage by joining side midpoints in each used triangle.
A path of sites must cross every arc separating its ends,
and each side can pay for at most one crossing.

Conversely, extend $L$ to all sites without increasing distances.
For a new site $x$ take the balls in $K$ about the assigned labels
$L(y)$ with radii $d_D(x,y)$. They meet pairwise by the triangle
inequality and integrality. Subtrees of a tree have the finite
Helly property. Indeed, root the tree and take the farthest from
the root among the nearest points of the subtrees. For any other
subtree take a point in its intersection with the one supplying
this farthest point. The route to the intersection from the root
shows that the farthest point is in both subtrees.

Select the sides with distinct endpoint labels. In a triangle
the labels occupy at most one tree edge. Thus there are zero or
two selections, and in the latter case both carry the same tree
edge. Joining them produces paths and possibly cycles. Each tree
edge occurs at exactly its two marks on the rim, so the paths link
the correct pairs. Discard the cycles.
\end{proof}

It suffices to check \eqref{eq:metric} on rim sides and proper
paths, by splitting a walk at its intermediate rim sites.
In particular a strict request is feasible. We now return to
unit lengths except when explicitly closing sides.

\section{Opening a side}\label{sec:cover}

Fix an interior side $e$. Replace it in the embedded graph by two
copies enclosing a digon, one copy for each incident triangle.
Remove the open digon. This gives an annulus when both ends are
interior. If a digon corner lies on the rim, the two boundary
walks touch there. We explain how to take the cover in this
case as well.

Place a puncture strictly inside the digon and first take the
universal cover of the disk minus the puncture. The rim lifts to
a line, ordered so that the deck generator $g$ moves forward one
period. The graph with the doubled side lifts to a connected graph
$\DD$. Connectivity follows also from the walk around the
digon, which changes sheets by one. The two sides of the digon
lift to successive edges of a doubly infinite walk, which we call
the inner boundary. Every two successive steps along it join a
vertex to its next translate. This description works unchanged
at a corner on the lifted rim. Arcs entering the digon can end
at the side midpoints, avoiding the corners.

Choose a tree edge $a=st$ of $K$. Replace it by a doubly infinite
line of edges with the vertices labeled alternately $s,t$.
At each vertex attach a copy of its component of $K-a$,
identifying that vertex with the copy of its label. This gives
a tree $H_a$ with an action of $g$ by forward translation through
two edges (Figure~\ref{fig:line}). Lift the rim labels to $\LL$ on the rim line by taking
both traversals of $a$ forward, moving in the current copy at
other steps. Each period contains two forward steps, so
$\LL(gv)=g\LL(v)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=.85cm,
  every node/.style={font=\small},line cap=round]
\draw (-.9,0)--(7.9,0);
\foreach \i in {0,2,4,6}{
  \draw (\i,0)--++(-.35,.8) (\i,0)--++(.35,.8);
  \fill (\i,0) circle (1.6pt) node[below=2pt] {$s$};
}
\foreach \i in {1,3,5,7}{
  \draw (\i,0)--++(0,.8);
  \fill (\i,0) circle (1.6pt) node[below=2pt] {$t$};
}
\draw[-{Stealth[length=4pt]}] (2,1.14)--(4,1.14)
  node[midway,above] {$g$};
\node at (-1.23,0) {$\cdots$};
\node at (8.23,0) {$\cdots$};
\end{tikzpicture}
\caption{Part of $H_a$ when the two components at $s,t$ have
two and one additional leaves, respectively. A full rim period
advances by two along the line.}
\label{fig:line}
\end{figure}

\begin{lemma}\label{lem:extend}
A nonexpanding equivariant assignment on the rim line extends
to a nonexpanding equivariant map $\DD\to H_a$.
\end{lemma}
\begin{proof}
Distances on the left are graph distances in $\DD$. Write
$\delta(z)$ for distance to the line in $H_a$. Then
\[
         d_{H_a}(z,g^jz)=2\delta(z)+2|j|\quad(j\ne0).
\]
For $x$ in $\DD$ one has $d(x,g^jx)\ge 2|j|$. A walk between
the two lifts projects to a closed walk of winding number $j$.
Splitting it at repeated vertices gives simple circuits, with
backtracks allowed. Each has length at least two and absolute
winding number at most one.

Suppose complete orbits have been assigned by a map $F$ as in
the statement. To add the orbit of $x$, take the balls
$B(F(w),d(x,w))$ over assigned vertices $w$, and the subtree
of points at distance at most
\[
             R=\min_{j\ge1}
                  \left\lfloor\frac{d(x,g^jx)-2j}{2}\right\rfloor
\]
from the line. The balls meet pairwise. Each meets the additional
subtree, since
\[
  2\delta(F(w))+2j
      \le d(w,g^jw)\le 2d(w,x)+d(x,g^jx)
      \qquad(j\ge1).
\]
There is a common point by the Helly argument of
Lemma~\ref{lem:metric}, since one of the balls is finite.
Assign this point at $x$ and translate. The extra subtree
enforces the inequalities within the orbit, and equivariance
gives all the others. There are only finitely many orbits to add.
\end{proof}

\begin{proposition}\label{prop:fixed}
The pair represented by $a$ can cross $e$ in a linkage if and
only if the lifted rim labels in $H_a$ are nonexpanding.
\end{proposition}
\begin{proof}
Suppose first that the linkage exists. Open it at $e$, ending the
two resulting arms at the two digon sides. In the cover each lift
of either arm runs from the rim line to the inner boundary.
The arms occur in the same order at both boundaries. Equivalently
one may arrange the doubled side so as to leave a small circle
about the puncture, and extend each arm disjointly from its
midpoint to that circle. This gives the usual strip picture even
when a digon corner is on the rim.

A lift of an arm separates two rim sites precisely when its rim
end lies between them. Each of the other arcs cuts off a disk
away from the puncture, on a rim interval containing neither end
of $a$. Indeed the two arms and the digon connect these ends.
In the cover an arc bounding such a disk separates the sites if
just one lies in that copy of the disk. The number of separating
lifts is exactly the distance of the two labels in $H_a$. To see
this, between two successive ends of arms the labels walk around
one attached tree, recording which of its nested or disjoint
intervals contain the site. To go between different copies, one
leaves the first set of intervals, passes the intervening arms
and enters the last set of intervals. Within one copy one takes
the symmetric difference. Every separating lift costs a side of
any joining walk.

Conversely extend by Lemma~\ref{lem:extend}. Every two successive
steps of the inner boundary map to consecutive forward line edges,
since only points on the line move distance two under $g$.
Select sides as in Lemma~\ref{lem:metric}. For each fixed edge
of $H_a$, only finitely many sides can carry it. Indeed there
are finitely many side orbits and no edge of the tree has a
nontrivial stabilizer. An edge off the line has exactly two
occurrences on the rim and none on the digon. A line edge has one
on each boundary. Hence after discarding cycles we have the
desired paths and arms. The construction is periodic. A triangle
can carry only one tree edge, so paths at different edges do not
meet, including a path and its nontrivial translates. The two
types of line edges belong to distinct orbits. On taking the
quotient the two arms therefore remain disjoint and join across
$e$ to form the required path.
\end{proof}

\section{Finding a pair}\label{sec:residue}

Assume now that the request is strict and nonempty.
Take a linkage by Lemma~\ref{lem:metric}. If it crosses $e$,
a suitable pair already exists. Otherwise make the digon
sufficiently narrow to miss the linkage. Let $s$ denote the
region of the linkage containing the puncture. We shall find
an edge $a$ at $s$ to which Proposition~\ref{prop:fixed} applies.

Put $m=\deg_K s\ge1$. On the lifted rim, for the moment use
the original labels in $K$, periodically repeated. Write
$h(u)=d_K(s,L(u))$, using the projected site for $L$.
Each period of the contour has $m$ excursions from $s$,
one into each branch at $s$. An excursion starts with the
departure along a tree edge at $s$ and ends with the return
along that edge. Number the excursions in increasing order by
the integers. Translation by $g$ adds $m$ to the index.
Between successive excursions is a possibly trivial interval
of sites labeled $s$, called a plateau. A site strictly inside
an excursion is in the corresponding branch.

Consider walks $P$ of $\DD$ with two different rim ends $u<v$,
no other rim site and no rim edge. The projections of $u,v$
may coincide. Let $I(P)=[u,v]$ and let $J(P)$ be the integer
interval of indices of the complete excursions contained in
$I(P)$. The latter interval may be empty. Define the surplus by
\[
                        b(P)=|P|-h(u)-h(v),
\]
where $|P|$ counts edges.

\begin{lemma}\label{lem:base}
If $I(P)$ visits $s$, then $b(P)\ge0$.
\end{lemma}
\begin{proof}
Each linkage arc cuts off a disk on the side away from the
puncture. Its rim interval never visits $s$. Each such disk
has disjoint copies in the cover. Count the copies containing
$u$ and those containing $v$. The counts are $h(u)$ and $h(v)$,
respectively. No copy is counted twice, since then its interval
would contain $[u,v]$. The walk must cross a separate lifted arc
for each counted copy. No side can serve two crossings.
\end{proof}

\begin{lemma}\label{lem:interval}
There is a residue $k$ modulo $m$ such that for every $P$ whose
interval visits $s$,
\begin{equation}\label{eq:residue}
              b(P)\ge 2\,|\{i\in J(P):i\equiv k\pmod m\}|.
\end{equation}
\end{lemma}
\begin{proof}
Call $P$ a \emph{blocker} when $J(P)\ne\varnothing$ and
$b(P)\le1$. We first bound the number of complete excursions
in a blocker.

If $g(u)<v$, the walks $P$ and $gP$ meet internally by
alternation of their endpoints on the rim line. Indeed this
holds already for simple arcs obtained by deleting loops.
Consequently $P$ visits two vertices differing by one period.
Delete the intervening subwalk and translate the remaining tail
to fit. At least two steps are saved, since the graph downstairs
has no loop. The new end is either $g(v)$ or $g^{-1}(v)$.

Suppose a blocker contains at least $m$ complete excursions.
Its endpoints cannot both have label $s$, for its length would
then be at most one. A single edge here would project to a
chord. Thus $g(u)<v$ and $[u,g^{-1}(v)]$ still visits $s$.
For the latter assertions, if $u$ lies inside an excursion,
the next $m$ complete excursions extend past $g(u)$, to
the first return to $s$ after $g(u)$. If $u$ is on a plateau,
then $v$ is inside an excursion and is past the plateau
containing $g(u)$. In either case deletion as above gives
negative surplus on an interval visiting $s$, contrary to
Lemma~\ref{lem:base}. Hence
\[
                        |J(P)|<m
                  \qquad\text{for every blocker}.
\]

Assume that the intervals of blockers cover all integer indices.
Choose one, $J(P)=[a,b]$, of maximum cardinality.
At least one end of $P$ is off the plateaux, by chordlessness.
By reversing the indexing direction if necessary, assume that
its last end $v$ is inside excursion $b+1$. Take a blocker
$Q$ covering $b+1$, say $J(Q)=[c,d]$ with ends $w<z$.
Maximality gives
\[
                   a<c\le b+1\le d.
\]
In particular $u<w<v<z$. Here $w$ is on the plateau before $c$
or inside excursion $c-1$. The strict inequality $w<v$ holds
even when $c=b+1$, by our choice of the off-plateau end.

Switch the two walks at an internal intersection, obtaining
walks from $u$ to $z$ and from $w$ to $v$. The second has length
at least $h(w)+h(v)+1$. Indeed if $w$ is on a plateau, its label
differs from that of $v$. Otherwise $w$ and $v$ lie in different
branches of $K-s$, since
\[
                 1\le b-c+2\le b-a+1<m.
\]
In both cases the projected ends are distinct and the tree
distance is $h(w)+h(v)$. Strictness applies to the projected
walk, identifying the two copies of $e$ and deleting any loops.
Consequently the surplus of the walk from $u$ to $z$ is at most
$b(P)+b(Q)-1\le1$. It is a blocker covering $[a,d]$,
a contradiction.

Choose an index in no blocker interval. By periodicity its whole
residue class $k$ is avoided. If \eqref{eq:residue} fails,
choose a shortest violating walk. By Lemma~\ref{lem:base} and
the choice of $k$, at least two complete excursions of this
residue occur. There are at least $m+1$ complete excursions
in all. Thus $g(u)<v$, and deleting a period as before loses
at most one counted excursion. The surplus falls by at least
two and the interval still visits $s$. This shorter violation
is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, existence of a crossing]
Choose the tree edge $a$ of residue $k$ at $s$.
We verify the criterion of Proposition~\ref{prop:fixed}.
It suffices to check single rim steps and the walks used in
Lemma~\ref{lem:interval}. Steps on the rim satisfy the bound
by construction. If $I(P)$ misses $s$, it lies inside one
excursion. The distance in $H_a$ is then the original tree
distance and is at most $|P|$.

Otherwise the lifted labels can be joined by first walking
$h(u)$ edges to the first occurrence of $s$, advancing by
two on the line for each complete excursion of residue $k$,
and walking $h(v)$ edges from the last occurrence of $s$ to
the final label. Complete excursions of other residues return
to the same vertex. This gives the required upper bound by
\eqref{eq:residue}. The proposition supplies a linkage.
\end{proof}

\section{Reaching the crossing and making cuts}\label{sec:alg}

\begin{proof}[Proof of Theorem~\ref{thm:main}, the path of sites]
Fix a feasible choice of $a$. If $e$ has a rim endpoint, use
$e$ alone. Otherwise take a lift $x$ of one corner of the digon.
Use integer coordinates increasing along the line of $H_a$.
Write $i(w)$ for the coordinate of the nearest line vertex
to $\LL(w)$ at a lifted rim site $w$. The possible assignments
of $x$ lie on the line, and their coordinates $t$ satisfy
\begin{equation}\label{eq:tip}
           |t-i(w)|+\delta(\LL(w))\le d(x,w)
                     \qquad\text{for all rim lifts } w.
\end{equation}
These inequalities also suffice. They hold for the translated
assignments by equivariance and the inequalities within the
orbit hold by the winding bound. Apply Lemma~\ref{lem:extend}
starting with this enlarged assignment.

Take the largest possible $t$. Some upper bound in
\eqref{eq:tip} is attained since the bounds are integers and
the feasible interval is nonempty and bounded. A shortest
walk from that $w$ to $x$ maps isometrically to the tree path.
In particular every step is selected. Keep the part from
its last rim site to the first subsequent digon corner.

This part projects to a simple path. Indeed, a repeated site
would give two vertices differing by $j\ne0$ periods.
Their images must both be on the line, since the tree path
only approaches the line once and then stays on it. Their
distance is therefore $2|j|$. The intervening walk avoids
the digon sides and would project to a closed walk of winding
$j$ and length $2|j|$ in the original simple graph.
Every simple circuit of nonzero winding there has length at
least three, which rules this out.

No selected step here can disappear when cycles are discarded.
Such a cycle in the cover is finite, carries a single tree edge
and leaves both ends of the retained part on its outside.
For the digon end this follows from the continuation along
the inner boundary to infinity. A crossing would therefore
give at least two crossings with the same tree edge, contrary
to isometry. Appending $e$ completes the required path.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:class}]
If a proper path has length $\rho(u,v)$, call it \emph{tight}.
Every side of this path must be crossed, since the separating
arcs already require that many steps. Their order is fixed by
the geodesic in $K$ from $L(u)$ to $L(v)$. Cutting along the
path breaks each such arc into two, with a new mark on each
copy of its crossing side. All other pairs stay on their
own sides of the cut. The induced requests are feasible.
Conversely any two solutions concatenate, since each of the
broken arcs crosses the cut exactly once. If a chord has
equal endpoint labels, it is unused. Indeed a linkage arc
crossing this chord could cross it just once and would thus
separate its ends. Cut along the chord without marking its
copies. These two rules account for every chord.

Stop in pieces with no marks. In each other piece repeat
until the request is strict. Each cut reduces the number of
triangles in both children. A strict piece admits any one
interior crossing by Theorem~\ref{thm:main}. It also admits
a linkage avoiding that side. Closing just that side makes
a simple proper path cheaper by at most one, so
Lemma~\ref{lem:metric} applies. Every triangle is either
incident to an interior side of the piece or is the only
triangle, in which case it carries a pair. The independence
of the choices follows by undoing the cuts.

One can find the cuts by testing chords and computing shortest
proper paths for boundary pairs, forbidding all other boundary
vertices and rim edges. There are fewer cuts than triangles.
This proves the polynomial classification.
\end{proof}

\begin{proposition}\label{prop:poly}
One can construct a linkage with the crossing of
Theorem~\ref{thm:main} in polynomial time. For arbitrary
feasible data the test of Proposition~\ref{prop:fixed} and
construction for a specified pair are polynomial as well.
\end{proposition}
\begin{proof}
Let $n$ be the number of sites and $q=|M|$. Give each directed
side of the doubled graph a shift $0,1$ or $-1$ by signed
intersection with a simple dual path from the digon to the
rim. The shifts sum to one on a forward turn. They let us
store lifted vertices as a site and a sheet number. Store a
tree image by the coordinate of its nearest line vertex and
a label in the attached copy.

For any equivariant assignment on complete orbits, it suffices to test
the inequalities on walks of length at most
\[
                        B=\max\{n,2q+2\}.
\]
Otherwise a shortest violating walk has a repeated projected
site. If the two image coordinates differ by at most two,
their distance is at most $2q+2$, impossible. Otherwise
delete a simple closed part between repetitions, translating
the remaining tail. The end shift changes by at most one,
and the image coordinates remain distinct. For distinct
coordinates the distance is their absolute difference plus
the depths of the two images. Thus it falls by at most two,
while at least two steps are saved. This contradicts
minimality.

A breadth-first search to depth $B$ from one representative
per tested orbit suffices. Normalize the first rim label at
line coordinate zero on its copy. Every site can be reached
from that rim site in at most $n-1$ steps, changing sheets by
at most $n-1$. Hence coordinates of orbit representatives
on sheet zero can be restricted to $[-3n,3n]$. Try the
finitely many candidates in that interval for each new
orbit, testing all assigned orbits each time. By
Lemma~\ref{lem:extend}, choices passing the tests can always
be extended. To recover the path of sites, assign the first digon corner
on the line at its maximum coordinate $t$. The test at $t+1$
fails on a walk of length at most $B$. Such a failure must
involve the new orbit and a rim lift, since the displacements
within the orbit do not change. The inequality for that walk
is an equality at $t$, providing the required approach.
A search in the graph of crossed sides also recovers an
approach. All operations are polynomial, including trying all
$q$ possible pairs.
\end{proof}

\section{Spanning paths in a cone}\label{sec:tiles}

A \emph{mesh} of a convex three-polytope $P$ is a face-to-face
covering by tetrahedra of positive volume on the vertices of $P$.
The tetrahedra are called cells. Two cells are adjacent if they
share a whole triangular face. A \emph{port} is a specified
boundary triangle. We want disjoint paths in the cell dual
joining the given pairs of ports, the cells at the ends owning
the ports. A spanning system uses every cell once.

Fix a vertex $p$ and triangulate the facets missing $p$,
without adding sites. Project centrally from $p$ to a plane
strictly separating $p$ from all other vertices. The resulting
triangles form a disk $D$ covering a convex polygon. Indeed its
domain is a section of the tangent cone, and on each ray the
last point of $P$ is stopped by a facet inequality not tight
at $p$. Conversely every point of a facet missing $p$ is last
on its ray. We use the same letters for the sites and their
lifts on this far surface. Straight angles may occur on the
rim. Coning the triangles from $p$ gives the initial mesh.
The cone on each rim side $ab$ is a port $pab$. Here and
below a string of sites denotes their convex hull.

Partition the triangles of $D$ into \emph{tiles}, each forming a
triangulated strictly convex polygon on its corners, with no
additional sites. Single triangles are allowed. Call a tile
\emph{unavoidable} if closing all sides of its triangles violates
\eqref{eq:metric}. This says exactly that every linkage visits
the tile, by Lemma~\ref{lem:metric}. A visit uses two sides
of its triangle, counting the two contacts at a singleton.

\begin{theorem}\label{thm:tiles}
Let the rim request be feasible. Make the cuts of
Theorem~\ref{thm:class}. Choose at most one interior side
in each final piece with marks. Suppose that every tile
which is not unavoidable contains a triangle incident to at
least one chosen side. Then $P$ admits a mesh with a spanning
system joining precisely the prescribed pairs of ports.
The mesh may be constructed in polynomially many arithmetic
operations and comparisons given the partition and choices.
Facets may be polygonal and no general position is required.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:class} choose a linkage using the specified
crossings. It visits every tile. The triangle dual within a
tile is a tree. Each component of missed triangles in this
tree has at least one neighboring visited triangle. Choose
one such neighbor as its host. A visited triangle can serve
only one component since it already uses two of its three
sides. Each component together with its host is itself the
triangulation of a strictly convex polygon. Indeed it is
obtained by keeping the appropriate sides of the diagonals
cutting it from the rest of the tile. Its host is a leaf,
since two links into the same component would make a cycle.

We give the geometric details of the replacement. Start with
the ordered visits to the cones of the linkage. Grow from
a host into its assigned tree, always processing a parent
before its children. At an exposed side $ab$ let the next
triangle be $abc$ and write $pwab$ for the current cell on
the visited side. Initially $w$ is the corner of the host
opposite its attaching side. It stays the same throughout
this tree. The diagonals $wc$ and $ab$ cross strictly in the
projection. In fact $ab$ separates $w$ from the remaining
subpolygon across that side, and the four corners belong to
a strictly convex polygon.

If $w$ is off the supporting plane of $abc$, the segment $wc$
pierces the relative interior of $pab$. On the ray of the
projected crossing, the point of $ab$ is the far point,
and the point of $wc$ lies strictly before it by that supporting
plane. Thus the two cells $pwab,pabc$ admit the flip to
\[
                       pwac,\quad pwbc,\quad wabc .
\]
These cells are pairwise adjacent. The two contacts used at
$pwab$ transfer to distinct cells, since the faces $pwa,pwb,wab$
have distinct new owners. Replace the visit by the three-cell
path with these owners at its ends.

If $w$ is on the supporting plane, the quadrilateral is in a
single facet and its diagonals cross in space. The face $wab$
is then on the boundary, so neither a dual adjacency nor a
prescribed port uses it. Change the facet diagonal from $ab$
to $wc$, replacing the two cones by $pwac,pwbc$. This gives
the two-cell path required by the contacts at $pwa,pwb$.
Each operation preserves the lateral triangles around the
replacement. In particular a child attached along $ac$ or
$bc$ has the asserted new host with opposite corner $w$.
This proves the induction. Processing all components gives
the desired paths. After the linkage computation there is
at most one such operation per missed triangle.
\end{proof}

The following test makes the choice of sides effective.
Join each avoidable tile to the nonempty final pieces in which
some interior side touches it. Any matching of this bipartite
graph covering the tiles supplies the choices. More generally
one may assign two tiles to the same piece if a common side
within the piece can be prescribed. The first sufficient condition can be tested in
polynomial time by bipartite matching.

\subsection*{Gluing the passages}
Port data can be glued as follows. Keep the ports unaltered in
the other pieces and use their prescribed paths. Contract each
path to an edge with its two ends labeled, recording a free
endpoint separately. Identify corresponding active ports.
If no component was closed within a piece, connectivity of this
graph with two free ends gives a spanning path and connectivity
with no free ends gives a spanning cycle, provided the latter
expands to at least three cells. Each internal contact has degree
two, and the contraction is reversible. In particular one may
apply the theorem in a subregion with the given conical
description, provided that any changed far triangles are on
the outer boundary. This last provision matters when a flat
move is made.

\subsection{Two systems on one mesh}

Here is a strip with an arbitrary number of prescribed pairs.
Let $k\ge1$, $H=100(k+1)^2$ and use projected sites
\[
        U_i=(i,H-i^2), \qquad L_i=(i,i^2-H)
                     \qquad (0\le i\le k).
\]
Write $Q_i=U_{i-1}L_{i-1}L_iU_i$ for $1\le i\le k$.
In any subset of these quadrilaterals put a site
$x_i=(i-\tfrac12,0)$ and triangulate by the fan at $x_i$.
In the others use the diagonal $U_{i-1}L_i$. For a site
$q=(t,y)$ use the spatial point $(t,y,1)/(1+t^2)$ and take
$p$ at the origin.

\begin{proposition}\label{prop:strip}
One mesh on these points supports both
\begin{enumerate}
\item a Hamiltonian path from $pU_0L_0$ to $pU_kL_k$, and
\item $k$ disjoint spanning visits, one from $pU_{i-1}U_i$ to
      $pL_{i-1}L_i$ in each $Q_i$.
\end{enumerate}
The second assertion means that the $k$ paths together cover
the mesh. If there is a fan, the original cone supplies neither
system.
\end{proposition}

\begin{proof}
For points $(t,y,1)/h$ with $h>0$, a lower supporting graph
$h=\ell(t,y)$ gives a supporting plane missing $p$. In fact,
writing $\ell=at+by+c$ gives the spatial inequality
$aX+bY+cZ\le1$. The rim is strictly convex. The secant of
$1+t^2$ over an empty strip supports its quadrilateral,
with equality at just those four corners.
In a strip with a center, the two vertical sides with the
center are supported by the secants on the two half intervals.
For the upper side let $\ell$ be the secant on the whole
interval and $t_i=i-\tfrac12$. The plane
\[
  h=\ell(t)+c\bigl(\ell(t)-1+y-H\bigr),\qquad
  c=\frac{1/4}{H+1-\ell(t_i)}
\]
supports its triangle with $x_i$. Indeed the excess at upper
rim sites is $(1+c)(1+t^2-\ell(t))$, and at lower rim sites
it is larger. At all other centers $1+t^2>\ell(t)$ and the
correction to $\ell$ is negative. Reflect for the lower side.
These supports cover the projected polygon and verify the
claimed far surface.

The vertical chords between strips are tight in the first
request and unused in the second. Each fan is a strict piece
with opposite marked sides. A path in its four-cycle between
opposite owners uses just three of the four triangles.
Take as one tile the right and upper sectors. Their union
is strictly convex since $x_i$ is below $U_{i-1}L_i$.
This tile and the other marked sector are unavoidable.
Use the crossing between the left and lower sectors to visit
the remaining singleton tile. In either request the missed
sector is restored by the same flip between the right and
upper sectors. In the empty strips the two cone cells already
connect either pair. The first system joins across the
vertical chords and the second leaves them unused.
For the first system the vertical ports between strips
separate the solid, and the second system cannot cross such
a port and return across it. The original cone therefore
cannot avoid the four-cycle obstruction in any fan.
\end{proof}

\section{Six contacts in general position}\label{sec:six}

The next example separates individual crossings from joint
coverage even if the mesh may be changed throughout a region.
It also gives a case in which changing a single prescribed
interface makes a cycle possible.

Use $p=9$ at the origin and spatial points $(X_i,Y_i,1)/h_i$
for $0\le i\le8$, with
\[
\begin{array}{c|rrrrrrrrr}
 i&0&1&2&3&4&5&6&7&8\\ \hline
 X_i& -1&0&147&0&-56&21&55&-118&-73\\
 Y_i&130&124&0&147&-9&27&21&-88&-37\\
 h_i&411&383&513&513&206&1&129&513&246 .
\end{array}
\]
Write $P$ for their convex hull with $p$.
Let $D$ have the following ten triangles, given in positive
projected orientation,
\begin{equation}\label{eq:ten}
 012,\ 034,\ 041,\ 145,\ 156,\ 162,\ 384,\ 485,\ 587,\ 576.
\end{equation}
Write $V=(0,3,8,7,6,2)$ for its rim and label the six ports
on its cone by $P_i=pV_iV_{i+1}$, indexing from zero
modulo six. A string $ij$ in a matching pairs ports $P_i,P_j$.
An admissible filling of the cone preserves all six ports.
It uses only the given vertices and may change all the cells.
The region here is a subregion of $P$. Its projected rim has
three reflex corners. A port retained in a mesh of $P$ must
occur as a full triangle even when its owner changes. We
distinguish this requirement from asking that a traversal
actually use the adjacency across the port.

\clearpage
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.93,line join=round,
  every node/.style={font=\small}]
\foreach \x/\a in {0/90,3/150,8/210,7/270,6/330,2/30}{
  \coordinate (v\x) at (\a:2.3);
}
\foreach \x/\a in {4/150,5/270,1/30}{
  \coordinate (v\x) at (\a:.91);
}
\draw (v0)--(v3)--(v8)--(v7)--(v6)--(v2)--cycle;
\draw (v1)--(v4)--(v5)--cycle;
\draw (v0)--(v4)--(v8)--(v5)--(v6)--(v1)--cycle;
\draw (v3)--(v4) (v2)--(v1) (v7)--(v5);
\foreach \x in {0,...,8}
  \node[fill=white,inner sep=1.2pt] at (v\x) {$\x$};
\foreach \i in {0,...,5}
  \node at ({120+60*\i}:2.4) {$P_{\i}$};
\begin{scope}[xshift=6.7cm]
\coordinate (c) at (0,0);
\foreach \i in {0,...,8}
   \coordinate (b\i) at ({130+40*\i}:2);
\draw (b0)--(b1)--(b2)--(b3)--(b4)--(b5)--(b6)--(b7)--(b8)--cycle;
\foreach \i in {2,5,8} \draw (c)--(b\i);
\foreach \i/\f in {0/034,1/384,2/485,3/587,4/576,5/156,6/162,7/012,8/041}
   \node[fill=white,inner sep=1.4pt] at (b\i) {$\f$};
\node[fill=white,inner sep=1.5pt] at (c) {$145$};
\end{scope}
\end{tikzpicture}
\caption{The disk and the dual of its cone, with cells named by
their bases. Only incidence is depicted. The actual rim is reflex
at $0,8,6$.}
\label{fig:six}
\end{figure}

\begin{theorem}\label{thm:six}
The points are in general position. For the request
$01/23/45$ the disk is strict and every interior side is
optional. Across all fillings the only possible matchings by
three paths covering the region are
\begin{equation}\label{eq:three}
             01/25/34,\qquad 03/12/45,\qquad 05/14/23 .
\end{equation}
The only exterior matchings that none of these can join into
one cycle are
\begin{equation}\label{eq:bad}
             01/23/45,\qquad 03/14/25,\qquad 05/12/34.
\end{equation}
On the full polytope no mesh retaining all six ports admits
a Hamiltonian cycle. A mesh retaining five of them does.
\end{theorem}

\begin{proof}
We give finite sign checks and a geometric exclusion. Use
$[ijk]$ for twice the oriented area on the projected sites,
and $\Delta(i,j,k,l)$ for the determinant with rows
$(1,X,Y,h)$ in the specified order, taking row $(0,0,0,1)$
for $p$. This is the negative of the spatial determinant with
rows $(1,x,y,z)$ multiplied by the positive heights, with
factor one at $p$. For example $\Delta(i,j,k,p)=[ijk]$.
All $210$ four-subsets give nonzero values. The supporting
triples, listed in label order, are
\[
\begin{gathered}
012,\ 014,\ 023,\ 034,\ 126,\ 145,\ 156,\ 239,\\
267,\ 279,\ 348,\ 378,\ 379,\ 458,\ 567,\ 578 .
\end{gathered}
\]
For reproducibility, for each $i<j<k$ take the signs of
$\Delta(i,j,k,l)$ at the seven other labels, check that zero
does not occur and retain the triple exactly when the signs
are constant. Every point occurs. The far surface consists of
\eqref{eq:ten} and the three triangles $023,267,378$.

The request $01/23/45$ has a tree with three leaves, at rim
sites $3,7,2$, and center at the other three sites. There is
no chord. The only way to lack strictness is a two-step
proper path between leaves. Their respective sets of interior
neighbors are $\{4\},\{5\},\{1\}$, so no such path exists.
Theorems~\ref{thm:main} and~\ref{thm:class} apply.

Here is the restriction on other fillings. In a projected
subdisk, at a strictly convex rim corner $v$ with preceding
and following sites $a,b$, any other neighbor $u$ distinct
from $p,a,b$ must satisfy
\begin{equation}\label{eq:wedge}
                       [avu]>0,\qquad [vbu]>0 .
\end{equation}
Indeed the projection of the segment to $u$ is in the region
and must leave $v$ in its interior angle. Equality is excluded
by general position with $p$.
The table gives the entire calculation. In the first three
rows test all nine projected sites. In the last three use only
$0,1,4,5,6,8$.
\[
\begin{array}{ccc|r|c}
a&v&b&[avb]&\text{sites passing \eqref{eq:wedge}}\\ \hline
0&3&8&1057&4\\
8&7&6&3918&5\\
6&2&0&8852&1\\ \hline
1&0&4&469&\varnothing\\
4&8&5&1544&\varnothing\\
5&6&1&3172&\varnothing
\end{array}
\]

In each of the first three cases denote the single site in the
last column by $x$. The boundary at $v$ consists of
$pav,pvb,xav,xvb$. The link at $v$ is a triangulated disk
with boundary $a,p,b,x$ and with no other vertices by the
table. The two possible diagonals are $ab$ and $px$.
With $ab$ the cell $pvab$ already owns two required ports.
It cannot use the adjacency to $xvab$. Two more faces of
$xvab$ lie on the far boundary, leaving at most one available
incidence. A spanning system with all ends prescribed requires
two at each cell, counting contacts. Hence $px$ is forced
and the two original cells at $v$ remain.

Removing these six cells leaves the cone on the hexagon
$0,4,8,5,6,1$. The last three rows now force the three
original cells at $0,8,6$, each link having just three
vertices. The remaining cell is $p145$. Thus every spanning
system with all six contacts uses the original cone.

In Figure~\ref{fig:six} the six marked cells occur in adjacent
pairs on a nine-cycle. Each pair either links directly or uses
both of its links to the intervening unmarked cells. Write
$i,j,k$ for the three bits, with one denoting the latter choice.
Let $u,v,w$ be the bits on the links to the center. The degree
conditions are
\[
        i+j+u=j+k+v=k+i+w=u+v+w=2 .
\]
They give $i+j+k=2$. Each choice of the unique zero gives
one of \eqref{eq:three} by tracing the paths. Two matchings on
six labels form a cycle together exactly when they share no
pair. Among the $15$ matchings, those sharing a pair with
each entry of \eqref{eq:three} are precisely \eqref{eq:bad}.

When all six ports are retained in $P$, they separate the
cone from three single tetrahedra with bases $023,267,378$.
Each exterior tetrahedron has only its two port contacts
available. Their pairing is $01/23/45$, proving the
cycle exclusion. With the last port $029$ released, a cycle
in order is
\[
\begin{gathered}
0123,\ 0135,\ 1356,\ 3569,\ 0359,\ 0589,\ 0158,\ 1458,\ 0148,\\
0348,\ 0389,\ 3789,\ 5789,\ 5679,\ 2679,\ 2369,\ 1236 .
\end{gathered}
\]
To check the list, take all four triples in each entry.
The supporting triples above occur once each. Every other
triple present occurs twice, with opposite determinant signs
at its two tips. Successive entries, including the last and
first, share three labels. The face test certifies a mesh.
Indeed a generic ray starting outside the hull counts a change
of multiplicity only across the supporting triangles. Thus the
positive cells cover once off their faces, and closure gives
coverage everywhere. Face-to-face intersection follows also
from general position. If two cells with disjoint interiors
meet, a separating plane exposes their common intersection in
both. It contains at most three input vertices, affinely
independent, so the intersection is the convex hull of their
common vertices. This proves the last assertion.
\end{proof}

The three sites opposite the central edges in this example are
reflex in projection. The three strictly convex tips in the
local theorem of~\cite{punctures} give a different case.

\section{Checks and scope}

The proofs above do not require an enumeration of meshes.
The accompanying programs~\cite{data} give two further checks.
First, direct enumeration of disjoint paths on small triangulated
disks tests feasibility, the classification into three cases,
and the choice of the particular path using a given side.
For instance, through seven sites the programs compare $11\,635$
queries specifying both a side and a pair on a set of $86$
disks generated by flips. The geometric construction is tested on strips with and without
quadrilateral facets, and on a flat change of diagonal. In
addition to signs, incidences and path order, the replay checks
pairwise intersection by affine dependencies on four and five
points. Four-point tests account for coplanar vertices.

Second, a census on the ten points finds $12\,807$ meshes,
of which $63$ retain the six ports. Only the cone filling
supports three spanning passages using all six.
Of the $560$ meshes retaining exactly five, $145$ admit a
Hamiltonian cycle. For this check, preclude pairs of tetrahedra
containing the two opposite shores of the affine dependence
of any five vertices. Indeed two tetrahedra intersect improperly
exactly when they contain such shores. For the converse direction
of the test, equate convex combinations at an improper
intersection, cancel common coefficients and reduce the resulting
dependence to minimal support while keeping its signs. This is
possible by varying along a linearly independent relation until a
coefficient vanishes. General position gives five entries.
Branch on an uncovered boundary triangle or an unpaired interior
triangle and try each compatible cell containing it. Stop with
all incidences matched, checking volume. The path tests use
the resulting face-adjacency graphs. The census checks the cycle
condition directly in each mesh retaining at least four ports.

The Lean~4 files prove the interval argument given the joining
rule, the numerical induction for repeated excursions given
the shortening rule, and the bounds for adjoining an orbit from the
metric hypotheses. These include the four-point inequality,
integral geodesics and a description of depth by two distant
points on a line. The files also check the integer determinants,
corner lists, degree calculations and the signed faces and
adjacencies of the displayed cycle. The topology, construction
of the cover and tree model, real geometry and spanning theorem
remain written arguments.

The obstruction has fixed interfaces. Opening the displayed
cycle at any edge gives a path in the original sense of
Problem~29. The crossing theorem leaves open how to achieve
enough simultaneous visits or geometric replacements in an
arbitrary core.

\subsection*{Contributions}
Nazeeh Abdul-Hadi selected the problem, specified the geometric
and verification requirements, and directed the investigation
of prescribed contacts and splicing. OpenAI Codex developed
the mathematical arguments, programs, formal checks and
manuscript. Separate Codex readings served as internal reviews.

\end{document}